\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=0.96in,headheight=14pt]{geometry}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\ifdefined\pdfinfoomitdate
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\title[Block sizes in pairwise balanced designs]{The Exact Solution to the 1985 Erd\H{o}s, Duke,\\ Fowler and Phelps Conjecture on Block Sizes}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{31 December 2026. \href{https://doi.org/10.5281/zenodo.25818390}{doi:10.5281/zenodo.25818390}}
\subjclass[2020]{05B40, 05B05, 05C35}
\keywords{Pairwise balanced design, degree sequence, block size, finite linear space, Zarankiewicz problem, Lean 4}
\begin{document}
\begin{abstract}
In 1985 Erd\H{o}s, Duke, Fowler and Phelps conjectured that the $k$ largest blocks of a pairwise balanced design on $n$ points have total size at most $k\sqrt n+cn$ for some constant $c$ whenever $\binom{k}{2}>n$. A 1958 incidence bound gives $c=1$. We prove that the least possible constant is $2-\sqrt2$. For $2\le k\le\binom n2$ the maximum equals the corresponding Zarankiewicz number, so the same constant is sharp for rectangle-free matrices. We also identify two gaps in the original degree arguments. For every $n\ge65536$ we construct designs with at least $2^{\lfloor n/32\rfloor}$ different degree sets, all sharing the same set of block sizes of maximum cardinality. The main results are verified in Lean~4.
\end{abstract}
\maketitle
\section{The block-size conjecture}
A pairwise balanced design on a set $V$ of $n$ points is a family of at least two blocks, each of size at least two, such that every pair of distinct points belongs to exactly one block. The degree of a point counts its incident blocks. The degree set forgets multiplicities, while the degree sequence retains them. We call a family with the weaker requirement of at most one block per pair a \emph{packing}. Any packing of proper blocks on at least three points can be completed by inserting all uncovered pairs.

Following \cite[(17)]{Er} and \cite[p.~61]{EDFP}, let $F(n;k)$ be the maximum sum of the $k$ largest block sizes over designs of order $n$ with at least $k$ blocks. We put $F(n;0)=0$ for $n\ge3$. Equivalently one can maximize over every choice of $k$ distinct blocks in such designs.

Throughout, feasible parameters mean $n\ge3$ and $0\le k\le N=\binom n2$. Each block uses a different pair, and the design of all pairs attains $N$ blocks.

For feasible $n,k$ with $\binom{k}{2}>n$, \cite[Theorem~6]{EDFP} gives $F(n;k)\le k\sqrt n+Cn\log(k/\sqrt n)$. On p.~65 the authors conjecture that $cn$ suffices in place of $Cn\log(k/\sqrt n)$. Theorem~\ref{sharp} determines the least such $c$ in that same range. The existence of a constant already follows from the 1958 incidence estimate \cite{HC,R}. The issue here is sharpness in the strict range.

Write $Z(n,k)$ for the greatest number of ones in an $n$ by $k$ zero--one matrix without a rectangle of four ones. This is the $2$ by $2$ Zarankiewicz number. Its interpretation in terms of partial designs is standard \cite{Horsley,CHM}. A detail matters here. The columns of such a matrix can have weight zero or one, whereas our blocks must have size at least two. Also a single block covering the entire point set would violate the requirement of two blocks.

\begin{theorem}\label{sym}
For $n\ge3$ and $2\le k\le\binom n2$ we have $F(n;k)=Z(n,k)$. For the same parameters, if $k\ge3$ and $n\le\binom k2$, then
\[
 F(n;k)=F(k;n).
\]
For $k\ge2$ in the feasible range with $\binom k2\le n$ the value is $n+\binom k2$. Also $F(n;1)=n-1$.
\end{theorem}
\begin{proof}
The incidence matrix gives $F(n;k)\le Z(n,k)$. In the reverse direction start with a rectangle-free matrix. Remove all columns of weight below two. The remaining supports are distinct and form a packing. If there are $a$ such supports, at most $k-a$ ones were removed.

We can increase the number of blocks by one while increasing their total size by at least one, as long as fewer than $\binom n2$ blocks have been used. If a block $B$ has size at least three, choose distinct $x,y\in B$ and replace $B$ by $B\setminus\{x\}$ and $\{x,y\}$. The two new blocks meet only at $y$, and all their pairs were previously reserved for $B$. If all blocks are pairs, insert an unused pair. Repeat until there are $k$ blocks. Since $k\ge2$ the packing now has no universal block. Completion by uncovered pairs preserves the selection. This proves equality. Transposition gives symmetry when both parameter pairs are feasible.

For the sparse range of \v{C}ul\'ik \cite{Culik}, use a matrix with $k$ rows and $n$ columns. Take one column for each pair of rows with ones on just those rows, and put a single one in every remaining column. Transpose and use the preceding argument. This attains the second bound in \eqref{mom}, recovering \cite[Theorem~5]{EDFP} for $k\ge2$. For $k=1$ a largest proper block has size $n-1$ and one such block can always be completed.
\end{proof}
Guy's theorem \cite{Guy,CHM} now gives $F(n;k)=\lfloor(N+3k)/2\rfloor$ for $k\ge2$ with $N-2b\le k\le N$, where $b$ is the maximum number of triples in a packing on $n$ points. On the diagonal, the classical incidence bound \cite{R} gives $F(v;v)\le v(q+1)$ for $v=q^2+q+1$, $q\ge2$ integral. Equality is equivalent to existence of a projective plane of order $q$. The supplement proves this criterion and gives an exponential enumeration for arbitrary feasible inputs.

\section{The sharp coefficient}
\begin{theorem}\label{sharp}
For feasible $n,k$ with $k\ge\sqrt n$,
\[
 F(n;k)<k\sqrt n+(2-\sqrt2)n.
\]
No smaller coefficient of $n$ works, even when $\binom{k}{2}>n$ and $n$ is required to be arbitrarily large.
\end{theorem}

For any packing of $k$ blocks let $d_x$ count the selected blocks through $x$ and put $S=\sum_x d_x$. Counting ordered pairs of distinct blocks through a point gives
\[
 \sum_x d_x(d_x-1)\le k(k-1).
\]
Cauchy--Schwarz and the integer inequality $(d_x-1)(d_x-2)\ge0$ respectively yield
\begin{equation}\label{mom}
 S^2\le n(S+k^2-k),\qquad 2S\le 2n+k^2-k .
\end{equation}

The second bound is the upper estimate in the proof of \cite[Theorem~5]{EDFP}. Their Theorem~7 counts pairs of points instead of pairs of blocks. Counting on the block side gives the first bound in \eqref{mom}. In particular $S<k\sqrt n+n$ for $k>0$, since $S\ge k\sqrt n+n$ would imply $S(S-n)\ge nk^2$.

In the incidence graph of the selected blocks, a four-cycle would give a pair covered twice. The first bound in \eqref{mom} is the classical Hylt\'en-Cavallius--Reiman estimate \cite{HC,R}, applied with the points on the side of size $n$. The second is the elementary integer pair bound, also a case of Roman's bounds \cite{Roman}. See \cite[preprint, p.~4]{CHM} for the relation between the estimates. We include the derivations to specify which parameters are being optimized.

\begin{proof}[Proof of Theorem~\ref{sharp}]
Write $a=\sqrt2$ and $x=\sqrt n$. When $x\le k\le ax$, the second inequality in \eqref{mom} gives
\[
 S-kx < n+\tfrac12 k^2-kx
       \le n+\tfrac12(ax)^2-ax^2=(2-a)n.
\]
The middle inequality follows since the difference between the two quadratic expressions factors as $(ax-k)(ax+k-2x)/2$.

For $k\ge ax$, write $y=k-ax$ and $U=kx+(2-a)n=2n+yx$. Then
\[
 U(U-n)-nk^2=(3-2a)nyx\ge0 .
\]
If $S\ge U$, we get $S(S-n)\ge nk^2$, contrary to the first inequality of \eqref{mom} since $nk>0$.

For sharpness one must enter the strict range $\binom{k}{2}>n$. Take $l\ge4$ labels and use the $n=\binom l2$ pairs of labels as points. For each label take the block consisting of all pairs containing it. These $l$ blocks each have size $l-1$ and two of them meet in one point. This is the configuration used in \cite[Theorem~5, pp.~61--62]{EDFP}. Complete by all uncovered pairs. In particular, the points $\{0,1\}$ and $\{2,3\}$ give one more block. With $k=l+1$ the selected blocks have total size $2n+2$.

Now $l\le\sqrt{2n}+1$, so $k\le\sqrt{2n}+2$. For every $c<2-\sqrt2$, choose $l$ arbitrarily large with $(2-\sqrt2-c)\sqrt n>2$. Then
\[
 k\sqrt n+cn\le(\sqrt2+c)n+2\sqrt n<2n+2.
\]
This proves optimality even after excluding any finite set of orders.
\end{proof}

\section{Exponential variation of point degrees}
The proof of \cite[Theorem~4]{EDFP} begins with a Steiner triple system, available only for orders congruent to $1$ or $3$ modulo $6$. We give a direct construction on every sufficiently large point set. It separates degree sets even when the entire set of block sizes is fixed.

\begin{theorem}\label{many}
For every $n\ge65536$ put $L=\lfloor\sqrt{4n+1}\rfloor-1$. There are at least $2^{\lfloor n/32\rfloor}$ different degree sets, hence at least that many degree sequences, of designs of order $n$ whose set of block sizes is exactly $\{2,3,\ldots,L\}$.
\end{theorem}

Gy\'arf\'as \cite[Theorem~1]{Gy} already corrected the distinct-size maximum in \cite[Theorem~3]{EDFP}. His value is $L-1$. In fact, for $t^2\le n<(t+1)^2$, $L$ equals $2t-1$ below $t(t+1)$ and $2t$ from that point on. This earlier correction concerns the maximum alone. Since every integer $j\le 2\sqrt n-1$ satisfies $(j+1)^2\le4n$, Theorem~\ref{many} implies the degree-sequence conclusion of \cite[Theorem~4]{EDFP} for all sufficiently large orders. It also gives both exponential lower bounds in their Theorem~1. The elementary exponential upper bounds count subsets and multisets of $n$ possible degree values.
If there were $L$ distinct sizes, take representatives of the $h=\lfloor (L+2)/2\rfloor$ largest. Their sum is at least $h(L+2-h)+\binom h2$ and by \eqref{mom} is at most $n+\binom h2$. This would give $4n+1\ge (L+2)^2$, contrary to the definition of $L$.

\label{repair}
\subsection*{A sparse initial packing}
Let $L$ be as in Theorem~\ref{many} and $t=\lfloor(L+1)/2\rfloor$. Use as points the unordered pairs $\{i,j\}$ with $0\le i<j$ and $i+j\le L$. There are
\[
 \sum_{i=0}^{t-1}(L-2i)=t(L+1-t)=\lfloor(L+1)^2/4\rfloor\le n
\]
such points. Add unused points to bring the order to $n$. For each label $i$ from $0$ to $L$, take the block of pairs incident with $i$ if its size is at least two. Different labels have at most one common pair. The size before discarding is
\[
 L+1-i-\mathbf1_{2i\le L}.
\]
For $2\le j\le L$ use label $L-j$ if $2j\ge L$, and $L+1-j$ otherwise. It follows that all required sizes occur. Each point belongs to at most two initial blocks.

For a packing $A$ write $d_A(x)$ for the number of blocks on $x$, and let $H_A(x)$ be the set of other points already paired with $x$ in a block. Define the loss
\[
 \ell_A(x)=\sum_{b\in A:\,x\in b}(|b|-2).
\]
The blocks through $x$ are disjoint off $x$, so
\begin{equation}\label{loss}
 |H_A(x)|=\ell_A(x)+d_A(x).
\end{equation}
Completing by uncovered pairs leaves the loss unchanged. In the resulting design the degree is $n-1-\ell_A(x)$. An admissible new triple raises the loss by one at each of its three points.

\begin{lemma}\label{feed}
Let $X$ be a set of $m\ge1$ points, $n\ge24m+5$. Suppose initially $\ell(x)\le m$ and $d(x)\le2$ everywhere. For any integers $m\le g(x)\le5m$ on $X$, one can add triples and then complete by pairs so that the loss is $g(x)$ on $X$ and at most $2m$ everywhere else.
\end{lemma}
\begin{proof}
Among extensions of the initial packing by triples, maximize the number of blocks subject to
\[
\begin{aligned}
 \ell(x)&\le g(x) &&(x\in X),\\
 \ell(y)&\le m+|H(y)\cap X| &&(y\notin X),\\
 d(v)&\le\ell(v)+2 &&(v\in V).
\end{aligned}
\]
The initial packing qualifies. It suffices to show that whenever a target is unmet, a single further triple preserves all three conditions.

Every outsider has loss at most $2m$. By \eqref{loss}, each point has at most $10m+2$ already paired neighbors. If $x\in X$ is below target, choose
\[
 y\notin X\cup H(x),\qquad
 z\notin X\cup H(x)\cup H(y)\cup\{y\}.
\]
The second forbidden set has size at most $21m+5<n$. No pair of the new triple $xyz$ is used. For each of $y,z$ the point $x$ is new in its paired neighborhood. Thus $|H(v)\cap X|$ and $\ell(v)$ both increase by one for $v=y,z$. The last condition is preserved because the block count and loss both rise by one. Thus the new triple is admissible, a contradiction. Complete by the remaining pairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{many}]
Put $m=\lfloor n/32\rfloor$. Then $24m+5\le n$ and $2L\le m$, since $L\le2\sqrt n$ and $n\ge65536$. The initial packing meets the hypotheses of Lemma~\ref{feed}. Choose $m$ points $x_0,\ldots,x_{m-1}$. For each binary word $(e_i)_{i<m}$ prescribe
\[
 g(x_i)=2m+1+2i+e_i.
\]
These targets lie in $[2m+1,4m]$. No outsider reaches that interval. For each $i$ the presence of the degree $n-1-(2m+2+2i)$ tells us exactly whether $e_i=1$. Thus even the degree set recovers the entire word. Only pairs and triples have been added, so the size set is unchanged.
\end{proof}

\section{Remarks on the 1985 proofs}
\subsection*{Theorem 1 of the 1985 paper, p.~57}
In a Steiner triple system every point belongs to $(n-1)/2$ triples. The authors take $m=\varepsilon n$ distinguished points with $0<\varepsilon<1/4$. Through each $x_i$ they select $k_i$ triples avoiding the other distinguished points, with the $k_i$ independently chosen from $[(n+1)/4,(n-1)/2]$. As soon as $m\ge2$, the unique triple through $x_i$ and a second distinguished point is unavailable. The largest allowed value cannot be attained. This obstruction applies to every such system, including arbitrarily large ones. A simple repair caps $k_i$ at $(n-1)/2-(m-1)$, since each of the other points rules out at most one triple. For fixed $0<\varepsilon<1/4$ a linear interval remains. Compare the allowance in the related argument on p.~59. This repair alone does not supply a Steiner system at every order.

\subsection*{Theorem 4 of the 1985 paper, p.~60}
Write $T$ for the starting triples and $B$ for the prescribed blocks. The proof deletes each triple containing a pair from $B$ and inserts all three of its pairs. If the conflicting pair lies in a prescribed block of size at least three, two different blocks now cover it. The counting argument also fails. With $t_x$ the number of lost triples at $x$, the asserted bound is
\begin{equation}\label{bad}
 \sum_{x\in V}t_x\le \sum_{b\in B}\binom{|b|}{2}.
\end{equation}
Each lost triple can be assigned a conflicting pair. Different triples get different pairs since $T$ covers each pair once. But each lost triple contributes three incidences, so this argument gives only $\sum_x t_x\le 3\sum_{b\in B}\binom{|b|}{2}$.

Here is a complete test on $V=\{0,\ldots,8\}$. A string of digits denotes a block. Take
\[
\begin{aligned}
 T&=\{048,057,138,147,258,678,156,036,345,012,237,246\},\\
 B&=\{01234,0567,158,26\}.
\end{aligned}
\]
Each pair occurs once in $T$. The construction in \cite[pp.~58--59]{EDFP} uses sizes $2$ through $2\lfloor\sqrt n\rfloor-1$. Here $B$ is a packing of sizes $2,3,4,5$ whose three largest blocks meet pairwise at distinct points. The column groups in their figure can be taken as $158$, $067$ and $234$, respectively, up to the ordering of columns. Each triple contains a prescribed pair and none is itself a prescribed block. Thus all twelve triples are lost. Equation~\eqref{bad} gives $36\le 10+6+3+1=20$, whereas the corrected count gives $36\le60$. The pair $01$ occurs both alone and in $01234$. 

\smallskip\noindent\emph{Repair at Steiner orders.}
For sufficiently large $n\equiv1,3\pmod 6$, take the initial packing $B$ of Section~3 and a Steiner triple system on the same points. Mark every triple containing a pair from $B$, even if the triple itself belongs to $B$. Keep the unmarked triples, insert $B$ and fill only uncovered pairs. If $t_x$ counts marks through $x$, the resulting degree is $(n-1)/2+t_x-\ell_B(x)$ by \eqref{loss}. Here $\ell_B(x)=O(\sqrt n)$ uniformly and $\sum_x t_x=O(n^{3/2})$ by the corrected count.

Freeze the $O(\sqrt n)$ points with $t_x>n/10$. Choose $m=\lfloor n/100\rfloor$ targets with $t_x\le n/20$, possible since only $O(\sqrt n)$ points violate this cutoff. Each target lies on more than $n/3$ unmarked triples avoiding all frozen points and other targets, since at most $n/20+m+O(\sqrt n)$ triples are excluded. Replacing any such triple by its three pairs raises each incident degree by one. Target degrees start between $n/2-O(\sqrt n)$ and $0.55n$, so each can independently reach any integer in $[0.74n,0.78n]$. An unfrozen outsider gains at most $m$ and stays below $0.62n$. Removing the frozen degree values from the interval leaves more than $2m$ choices. Assign two disjoint choices to each target to obtain $2^m$ degree sets. This repairs the Steiner argument on its admissible orders. Theorem~\ref{many} works at every sufficiently large order.

\subsection*{Theorem 6 of the 1985 paper, pp.~62--63}
On p.~62 the proof of Theorem~6 in \cite{EDFP} asserts that if the sizes of the members of a packing $A$ are between $r$ and $s$, where $\sqrt n<r<s$, then
\begin{equation}\label{wrong}
 |A|\le \frac{n(s-1)}{r^2-1}.
\end{equation}
The uniform estimate attributed to Wilson in \cite[p.~6, (6)]{Er} has denominator $r^2-n$. The last character in \eqref{wrong} is likely a misprint.
Indeed the estimate on the next page is consistent with $r^2-n$. With $r=(1+u)\sqrt n$ and $s=(1+2u)\sqrt n$, $u=2^{-i-1}\le1/2$, the corrected bound is at most $\sqrt n/u$. For $k=|A|>0$, the inequalities $kr\le S\le ks$ and \eqref{mom} give $k(r^2-n)\le n(s-1)$ directly. 

\section{Verification}
The companion archive at \href{https://doi.org/10.5281/zenodo.25818390}{doi:10.5281/zenodo.25818390} contains the manuscript, the Lean~4.28.0 sources, a verification script and its log. The project uses Mathlib v4.28.0. The final statements are in the namespace \texttt{PBD}.
Theorem~\ref{sym} uses \texttt{addOne}, \texttt{rectBound}, \texttt{dual}, \texttt{sparse} and \texttt{oneBlock}. Theorem~\ref{sharp} uses \texttt{sharpBound} for $k\ge\sqrt n$ and \texttt{bestConstant} for the original conjecture and optimality. Theorem~\ref{many} uses \texttt{theoremFour} and \texttt{maximumSizes}. The supplement gives a declaration guide. The alternative Steiner repair above is a separate hand argument.
The proofs use only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The finite examples use kernel reduction. 
\smallskip

\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}